\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[width=161mm,height=239mm,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A symmetric basis and complemented copies of all subspaces},
  pdfauthor={Samir Hamad},pdfsubject={Functional analysis}}
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\en}{\mathcal E}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks[2]
\title[Symmetric bases and complemented copies]{A symmetric basis and complemented copies of all subspaces}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 28, 2026}
\begin{document}
\raggedbottom

\begin{abstract}
We construct a non-Hilbertian Banach space with a symmetric basis
in which every closed subspace has a complemented
isomorphic copy. This answers Question~13 of Johnson and Szankowski.
The space is reflexive and the isomorphism and projection constants are
uniform over all subspaces. The finite-dimensional construction uses two
right inverses of a common operator. A linear combination cancels the
leading term contributed by each new block of coordinates. The resulting
estimates hold simultaneously in the space norm and in the Euclidean
norm, which allows passage to arbitrary closed subspaces by a common
rearrangement of coordinates.
\end{abstract}
\maketitle

\section{Introduction}

Johnson and Szankowski \cite[Theorem~4.1]{JS} constructed a separable
non-Hilbertian Banach space which is complementably universal for all
subspaces of all its quotients. In the same paper they obtained a
non-Hilbertian space with a symmetric basis all of whose subspaces
have the approximation property. Their Question~13 asks whether a
non-Hilbertian space with a symmetric basis can be complementably
universal for its own subspaces.

\begin{mainthm}
Over either the real or the complex field there exist a reflexive
Banach sequence space $X\subset\ell_2$ with a normalized $1$-symmetric
basis and a constant $K<\infty$ with the following properties.
The space $X$ is not isomorphic to a Hilbert space. For each closed
linear subspace $Y\subset X$ there are linear operators
\[
 J:Y\longrightarrow X,\qquad R:X\longrightarrow Y,\qquad
 RJ=I_Y,\qquad \|J\|,\|R\|\le K .
\]
In addition,
\[
 |Jy|_2\le K|y|_2\quad(y\in Y),\qquad
 |Rx|_2\le K|x|_2\quad(x\in X).
\]
\end{mainthm}

Thus $JR$ is a projection onto $JY$ and both its norm and the
distortion of $J$ are at most $K^2$. The distinction between $Y$
and $JY$ is essential. By the theorem of Lindenstrauss and
Tzafriri \cite{LT}, some closed subspace of our space admits no
bounded projection onto it in its original position.

We use the symmetric tail estimates, the approximation of matrices
on sparse vectors and the weighted difference method developed in
\cite[Sections~2, 3 and~5]{H}. All the estimates needed here are
proved below. The problem of finding complemented copies allows us
to add a full set of auxiliary coordinates at each step. We realize
these coordinates by disjoint constant vectors in a single symmetric
sequence space. There is no need to identify a basis of a given
subspace or to invoke a theorem on bases of finite-dimensional graphs.

For the finite-dimensional argument, given a subspace
$E$ of a coordinate section, we add a large multiple of the squared
Euclidean distance to $E$ to the squared norm. Euclidean projection
onto $E$ is then bounded from the resulting space into the original
one. We factor the identity of the space with this extra term through
a space of coefficients. The main point is to control the change of
the right inverse when one more block is added. Two recursions with
different contraction factors give the cancellation in
\eqref{eq:cancel} below. For the passage to infinite dimension, the
two Euclidean bounds in the Main Theorem allow us to retain the
identity $RJ=I$ in a limit of finite-dimensional factorizations.

\section{A symmetric norm and its finite sections}\label{sec:space}

Write $\F=\mathbb R$ or $\mathbb C$. We use $|\cdot|$ for the
Euclidean norm, including the norm of $\ell_2$, and write
$A[x]=\langle Ax,x\rangle$ for a self-adjoint operator $A$.
The relations $\lesssim$ and $\asymp$ use absolute constants unless
otherwise indicated. All sums indexed by $i<N$ start at $i=0$.
For a vector in a coordinate space let
\[
 \sigma_k(x)=\min_{\#F\le k}|x-P_Fx|,
\]
where $P_F$ is coordinate restriction with zeros elsewhere.
A minimizing set keeps $k$ largest coordinates in modulus, or all
coordinates if there are fewer than $k$.

We shall choose a single sequence of integers $(k_i)_{i\ge0}$ with
\begin{equation}\label{eq:growth}
 k_0=4,\qquad k_{i+1}\ge k_i^2.
\end{equation}
The additional conditions will be imposed in
Section~\ref{sec:cuts}. For $x\in c_{00}$ put
\begin{equation}\label{eq:rho}
 \rho(x)^2=|x|^2+\sum_{i\ge0}2^i\sigma_{k_i}(x)^2,\qquad
 K_k(x)=\inf_{x=u+v}\bigl(|u|+k^{-1/2}\|v\|_1\bigr).
\end{equation}
Here $u\in\ell_2$ and $v\in\ell_1$. Let $X$ be the completion
of $c_{00}$ for the norm
\begin{equation}\label{eq:X}
 \|x\|_X^2=|x|^2+\sum_{i\ge0}2^i K_{k_i}(x)^2 .
\end{equation}

\begin{lemma}\label{lem:X}
The norm in \eqref{eq:X} satisfies $\rho(x)\le\|x\|_X\lesssim\rho(x)$.
The space $X$ embeds continuously into $\ell_2$, is reflexive, has a
$1$-symmetric unit vector basis and is not isomorphic to a Hilbert
space.
\end{lemma}

\begin{proof}
Each $K_k$ is a norm on $\ell_2$ between $k^{-1/2}|\cdot|$ and
$|\cdot|$. For $v\in\ell_1$, every coordinate left after its $k$
largest coordinates are removed has modulus at most $\|v\|_1/k$.
It follows that $\sigma_k(v)\le k^{-1/2}\|v\|_1$. Applying this to a
decomposition in \eqref{eq:rho} gives $\sigma_k(x)\le K_k(x)$.
For $i\ge1$ put the $k_{i-1}$ largest coordinates of $x$ in $v$.
Then
\[
 K_{k_i}(x)\le \sigma_{k_{i-1}}(x)
       +\sqrt{k_{i-1}/k_i}\,|x| .
\]
Since $\sum_{i\ge1}2^i k_{i-1}/k_i$ is bounded by an absolute
constant by \eqref{eq:growth}, this proves the comparison.

The diagonal map $x\mapsto(x,(2^{i/2}x)_{i\ge0})$ embeds $X$
isometrically as a closed subspace of
$\ell_2\oplus_2(\bigoplus_{i\ge0}(\ell_2,K_{k_i}))_{\ell_2}$.
This sum is reflexive. Its first coordinate determines all the others
by continuity, giving the asserted inclusion in $\ell_2$.
The norm is invariant under permutations and changes of phase.
Coordinate projections are contractions, so density gives the basis
assertion. In particular $(e_j/\|e_1\|_X)_{j\ge1}$ is a normalized
$1$-symmetric basis. The comparison with $\rho$ extends to $X$, as
is also seen by taking increasing initial sections in both formulas.

If $X$ were isomorphic to a Hilbert space, averaging an equivalent
squared Hilbert norm over signs would give $\|x\|_X\asymp |x|$ on
$c_{00}$, with constants allowed to depend on the isomorphism.
For the Euclidean unit vector constant on $2k_i$ coordinates and
zero elsewhere we have $\rho(x)^2\ge 2^{i-1}$. This contradicts
the comparison.
\end{proof}

\subsection{Realizing weighted coordinates}

Fix integers $n,N\ge1$, put $V=\F^n$, and give
\[
 Z=V\oplus \bigoplus_{i=0}^{N-1}V_i,\qquad V_i=\F^n,
\]
its usual Euclidean structure. We denote its vectors by
$z=(a,u_0,\ldots,u_{N-1})$. When applying $\rho$ to $z$ we take the
decreasing rearrangement of the whole list of scalar coordinates.
Set
\begin{equation}\label{eq:W}
 W(z)^2=\rho(z)^2+\sum_{i<N}2^i|u_i|^2 .
\end{equation}

\begin{lemma}\label{lem:blocks}
There exists a Euclidean isometry $D:Z\to\ell_2$ with finitely
supported columns such that
\[
 \|Dz\|_X\asymp W(z),\qquad W(D^*x)\lesssim\|x\|_X\quad(x\in X).
\]
Here $D^*$ denotes the Euclidean adjoint.
\end{lemma}

\begin{proof}
Use distinct unit vectors for the coordinates of $a$. Replace each
scalar $b$ in $u_i$ by $k_i$ copies of $b/\sqrt{k_i}$, all supports
being disjoint. The result is $Dz$. Removing $k$ entries affects
at most $k$ original coordinates, so $\sigma_k(Dz)\ge\sigma_k(z)$.
For $i\ge1$, removing $k_{i-1}$ entries leaves at least half the
squared mass of every block of length $k_i$. Thus
$\sigma_{k_{i-1}}(Dz)^2\ge |u_i|^2/2$. These bounds and
$|Dz|=|z|$ give $W(z)\lesssim\rho(Dz)$.

Conversely, among the $k_s$ largest coordinates of $z$, keep the
ones in $a$ or in $u_i$ with $i\le s$. Their images use at most
$k_s^2\le k_{s+1}$ coordinates. Hence
\[
 \sigma_{k_{s+1}}(Dz)^2\le
 \sigma_{k_s}(z)^2+\sum_{s<i<N}|u_i|^2 .
\]
Sum with weights $2^{s+1}$ and use $\sigma_{k_0}(Dz)\le |z|$.
This gives the other bound. The map $DD^*$ is coordinate
restriction followed by averaging on each block. It is contractive
on $X$ by symmetry, so the estimate for $D^*$ follows.
\end{proof}

\section{Approximation on sparse vectors}\label{sec:local}

The degree of a matrix is the maximum number of nonzero entries in
a row or a column. A family of matrices, possibly of different sizes,
is called \emph{localized} if it is uniformly bounded in Euclidean
operator norm and if, for every $\delta>0$, each matrix is within
$\delta$ in this norm of a matrix of degree at most $d(\delta)$.
The bound $d(\delta)$ must be common to the family. Finite sums,
products and adjoints preserve this property, as do fixed finite
block matrices with localized entries. Indeed degrees add for sums
and multiply for products. Uniform polynomial approximation gives
the same conclusion for continuous functions of self-adjoint
matrices with spectra in a common compact interval.

The following lemma is the part of the approximation argument in
\cite[Section~3]{H} needed here. It only involves tests on vectors
of prescribed support size. No estimate for traces is required.

\begin{lemma}\label{lem:local}
Fix $m\ge1$ and $\eps>0$. To every finite matrix $0\le A\le I$
one can assign a matrix $C$ with $0\le C\le I/2$ so that the family
of all the assigned matrices is localized, with bounds depending
only on $m,\eps$. Whenever $\#\supp x\le m$, we have
\begin{align}
 A[(I-C)x]+|Cx|^2 &\le C[x]+\eps |x|^2, \label{eq:fwd}\\
 C[x]+|Cx|^2 &\le A[x]+\eps |x|^2 . \label{eq:bwd}
\end{align}
\end{lemma}

\begin{proof}
For $B=A(I+A)^{-1}$ the scalar identities
\[
 t(1-b)^2+b^2=b,\qquad t-b=\frac{b^2}{1-b},
 \qquad b=\frac{t}{1+t}
\]
give both inequalities with zero error for every $x$. We will
approximate the two inequalities simultaneously. Approximating
$B$ in operator norm by matrices of bounded degree is unnecessary.

For a positive integer $r$ form $T_r(A)$ by retaining precisely the
entries of $A$ of modulus at least $1/r$ and setting the others
equal to zero. Since each row and column has Euclidean norm at most
one, the degree is at most $r^2$ and $\|T_r(A)\|\le r$ by the row
and column sum bounds. Put
\[
 g(t)=\frac{c(t)}{1+c(t)},\qquad
 c(t)=\min(1,\max(0,t)),\qquad B_r(A)=g(T_r(A)).
\]
For fixed $r$ the family $B_r(A)$ is localized, and
$0\le B_r(A)\le I/2$.

For a unit vector $x$ with at most $m$ nonzero coordinates define
\[
 \begin{split}
 F_1(A,x,C)&= A[(I-C)x]+|Cx|^2-C[x],\\
 F_2(A,x,C)&= C[x]+|Cx|^2-A[x].
 \end{split}
\]
Both functions are convex in $C$. Let $\mathcal K$ be the closure
in $[-4,4]^{\N}$ of all sequences
\[
 \bigl(F_l(A,x,B_r(A))\bigr)_{r\ge1},
\]
where the dimension, $A$, $x$ and $l\in\{1,2\}$ vary. We claim that
\begin{equation}\label{eq:records}
 \limsup_{r\to\infty} v_r\le0\qquad(v\in\mathcal K).
\end{equation}

\smallskip
\noindent\emph{Passage to a countable coordinate set.}
Fix $v$ and a sequence of tests converging coordinatewise to $v$,
with $l$ fixed after passage to a subsequence. In each test mark the
support of $x$. For $s=1,2,\ldots$ take the set of indices reachable
from these marks in at most $s$ steps along entries of modulus at
least $1/s$. The sets are nested, and their sizes are bounded in
terms of $m,s$ since each step has at most $s^2$ choices.

Relabel each finite coordinate system in order of entry into these
sets, starting with the marks. By diagonal extraction we can assume
that the sizes of the marked set and of each successive set eventually
stabilize, and that on each such finite set the entries of $A$ and
the marked coefficients converge. We can also fix, eventually, each
of the finitely many decisions to retain or delete an entry at
thresholds $1/r$, $r\le s$, on the $s$th set. This last choice
allows for entries which converge in modulus to a threshold.

The limiting entries define a positive contraction $A_\infty$ on
the $\ell_2$ space of the union of the limiting sets, by testing
finite sections. Write $x_\infty$ for the limiting unit vector.
The stabilized decisions give matrices $T_{r,\infty}$ of degree
at most $r^2$ and norm at most $r$. For fixed $r$ and a polynomial
$p$ of degree $d$, the vectors $p(T_r(A))x$ are supported on the
set for $s=\max(r,d,1)$, and their coordinates there converge to
those of $p(T_{r,\infty})x_\infty$. Consequently all the quadratic
expressions in $F_l$ with $C=p(T_r(A))$ converge, including the
one with $A$ applied between the two tested vectors. Uniform
polynomial approximation to $g$ on $[-r,r]$ gives
\[
 v_r=F_l(A_\infty,x_\infty,g(T_{r,\infty})) .
\]

\smallskip
\noindent\emph{Removing the thresholds.}
Each entry of $T_{r,\infty}$ is zero or the corresponding entry
of $A_\infty$, and each nonzero limiting entry is eventually
retained as $r\to\infty$. Square summability of the columns gives
$T_{r,\infty}y\to A_\infty y$ for finitely supported $y$.
The bounds on $\|T_{r,\infty}\|$ depend on $r$, so we give the
argument for strong convergence after applying $g$.

Since $g$ is $1$-Lipschitz on $\mathbb R$, the spectral theorem
gives $|(g(T)-g(b)I)y|\le |(T-bI)y|$ for each bounded self-adjoint
$T$ and each $b\in[0,1]$. Applying this to $T_{r,\infty}$ and
$A_\infty$ and using convergence on finitely supported vectors gives
\[
 \limsup_r |(g(T_{r,\infty})-g(A_\infty))y|
 \le 2|(A_\infty-bI)y|
\]
first for finitely supported $y$, then for all $y$ since $g$ is
bounded. Decompose $y$ into orthogonal spectral components of
$A_\infty$ for a partition of $[0,1]$ into $q$ intervals of equal
length. Use the midpoint of each interval for $b$ on that component.
The triangle inequality and Cauchy--Schwarz bound the last upper
limit by $|y|/\sqrt q$. Thus $g(T_{r,\infty})$ converges strongly
to $A_\infty(I+A_\infty)^{-1}$. The scalar identities at the
start of the proof now imply \eqref{eq:records}.

\smallskip
\noindent\emph{A common convex combination.}
Let $\phi_r(v)=v_r$ on the compact metrizable space $\mathcal K$.
Some finite convex combination of the $\phi_r$ has supremum
less than $\eps$. Indeed, otherwise the convex hull would be
disjoint from the open convex set
$\{f\in C(\mathcal K,\mathbb R):\sup f<\eps\}$. By separation there
would be a nonzero continuous linear functional bounded above on
this open set and taking values at least as large on the convex
hull. It is positive, since arbitrarily large multiples of any
nonnegative function can be subtracted within the open set.
After normalization it is integration against a probability measure
$\nu$ with $\int\phi_r\,d\nu\ge\eps$ for every $r$. This contradicts
\eqref{eq:records} by the reverse Fatou inequality for uniformly
bounded functions.

With the coefficients of this combination put $C=\sum_r a_r B_r(A)$.
Convexity of both $F_l$ proves \eqref{eq:fwd} and \eqref{eq:bwd}
by homogeneity. The same finite list of coefficients works for all
dimensions and all $A$, which gives the asserted localization.
\end{proof}

\section{Two right inverses}\label{sec:lift}

On $V$ take any $0\le C_i\le I/2$, $0\le i<N$. We construct
operators on the Euclidean spaces $V,Z$ of Section~\ref{sec:space}.
Write $Z_j=V\oplus\bigoplus_{i<j}V_i$, viewed as a subspace of
$Z$ by adjoining zeros. Define $S_j:Z\to V$ by
\begin{equation}\label{eq:S}
 S_0z=a,\qquad S_{i+1}z=(I-C_i)S_i z+C_i^{1/2}u_i .
\end{equation}
Thus $S_j$ uses only coordinates in $Z_j$. Each $S_j$ is a
contraction. Indeed the row operator $(I-C_i,\ C_i^{1/2})$
multiplied by its adjoint is $I-C_i+C_i^2\le I$. Induction gives
$|S_jz|^2\le |a|^2+\sum_{i<j}|u_i|^2$.

\begin{lemma}\label{lem:lift}
There are linear maps $L_j:V\to Z_j$, $0\le j\le N$, such that
\begin{equation}\label{eq:lift}
 S_jL_j=I,\qquad |L_jx|\le 12|x|,\qquad
 |(L_{j+1}-L_j)x|\le 20|C_j x|\quad(j<N).
\end{equation}
For fixed $j$, the families of $L_j$ and $S_j$ are localized
whenever the families of $C_0,\ldots,C_{j-1}$ are localized,
independently of the matrices from index $j$ onwards.
\end{lemma}

\begin{proof}
For $\lambda=1,2$ and terminal value $b_j=x$ run the recursion
\[
 b_i=(I-\lambda C_i)b_{i+1}\qquad(i=j-1,\ldots,0).
\]
Define $L_j^\lambda x$ to have first coordinate $b_0$ and blocks
\[
 u_i=C_i^{1/2}\big((1+\lambda)I-\lambda C_i\big)b_{i+1}
 \quad(i<j),\qquad u_i=0\quad(i\ge j).
\]
The identity
\[
 (I-C_i)(I-\lambda C_i)+C_i\big((1+\lambda)I-\lambda C_i\big)=I
\]
gives $S_i L_j^\lambda x=b_i$ for $0\le i\le j$. Also
\[
 |b_i|^2+\lambda C_i[b_{i+1}]\le |b_{i+1}|^2
\]
since $\lambda C_i\le I$. Summing and estimating the auxiliary blocks
gives
\[
 |L_j^\lambda x|^2
 \le |b_0|^2+(1+\lambda)^2\sum_{i<j}C_i[b_{i+1}]
 \le |b_0|^2+\frac{(1+\lambda)^2}{\lambda}(|x|^2-|b_0|^2).
\]
Thus $\|L_j^\lambda\|_{2\to2}\le(1+\lambda)/\sqrt{\lambda}$.

Write $\iota_j:V\to Z$ for insertion in block $V_j$. The change
when the terminal index is advanced by one is
\[
 L_{j+1}^\lambda x
 =L_j^\lambda(I-\lambda C_j)x+
 \iota_j C_j^{1/2}\big((1+\lambda)I-\lambda C_j\big)x .
\]
For $L_j=3L_j^1-2L_j^2$, the coefficients add to one and the term
in $C_j^{1/2}$ cancels. More precisely,
\begin{equation}\label{eq:cancel}
 (L_{j+1}-L_j)x=(-3L_j^1+4L_j^2)C_jx+\iota_j C_j^{3/2}x .
\end{equation}
This proves \eqref{eq:lift}. The formulas for $S_j$ and $L_j$
use only finitely many sums, products and continuous functions of
the earlier matrices. Inserting or removing zero blocks does not
increase the degree, so localization follows.
\end{proof}

\section{One sequence of support sizes}\label{sec:cuts}

We specify the remaining conditions on $(k_i)$. Fix
$\eps_i=4^{-i-1}$, so $\sum_{i\ge0}2^i\eps_i<\infty$.
At stage $i$, we have already chosen $k_i$ and the families of
admissible matrices $C_0,\ldots,C_{i-1}$. These families are
localized. By Lemma~\ref{lem:lift}, for all choices from them
in a common dimension, the maps $S_i,L_i$ have approximations
of degree at most $d_i$ with operator norm error at most $\eps_i$.
This also holds for $i=0$ with $d_0=1$. Choose
\begin{equation}\label{eq:cuts}
 k_{i+1}\ge\max\{k_i^2,d_i k_i\}.
\end{equation}
Apply Lemma~\ref{lem:local} with $m=k_{i+1}$ and $\eps=\eps_i$.
Fix the resulting assignment $A\mapsto C^{(i)}(A)$ for all positive
contractions $A$. Its range is the family of admissible $C_i$.
This completes the induction. In particular,
\begin{equation}\label{eq:sparse-images}
 \sigma_{k_{i+1}}(S_i z)\le\eps_i|z|,\qquad
 \sigma_{k_{i+1}}(L_i x)\le\eps_i|x|
\end{equation}
for inputs with at most $k_i$ nonzero coordinates. Indeed the
approximating matrices send such inputs to vectors with at most
$d_i k_i$ nonzero coordinates.

Now take any $n,N$ and any $0\le C_N\le I/2$ on $V$. Starting
at $N-1$, choose the actual matrices in the reverse order by
\begin{equation}\label{eq:back}
 C_i=C^{(i)}(2C_{i+1})\qquad (i=N-1,\ldots,0).
\end{equation}
No degree condition is placed on $C_N$. For all $x$ with at most
$k_{i+1}$ nonzero coordinates we obtain
\begin{align}
 2 C_{i+1}[(I-C_i)x]+|C_i x|^2
       &\le C_i[x]+\eps_i|x|^2,\label{eq:forward}\\
 C_i[x]+|C_i x|^2
       &\le 2 C_{i+1}[x]+\eps_i|x|^2 .\label{eq:reverse}
\end{align}
The construction of $(k_i)$ used the whole range of each preceding
assignment. Thus the same sequence works for every terminal matrix,
dimension and number of steps.

\section{Weighted differences and the finite-dimensional estimate}
\label{sec:estimate}

Assume for this section that
\begin{equation}\label{eq:dim}
 (N+1)n\le k_N .
\end{equation}
On $Z$ and on $V$ the summands in $\rho^2$ then vanish for $i\ge N$.
For a finite sequence $f_\bullet=(f_0,\ldots,f_N)$ in a
Euclidean coordinate space write
\[
 \Delta f_i=f_{i+1}-f_i,\qquad
 \en(f_\bullet)=|f_0|^2+\sum_{i<N}2^i|\Delta f_i|^2 .
\]
We use the elementary inequalities
\begin{equation}\label{eq:hardy}
 \max_{0\le i\le N}|f_i|^2+
 \sum_{i<N}2^i|f_N-f_i|^2\lesssim\en(f_\bullet).
\end{equation}
For the maximum apply Cauchy--Schwarz to the sum of the increments,
using $\sum_{i\ge0}2^{-i}=2$. For the sum use
\[
 2^{i/2}|f_N-f_i|
 \le\sum_{r=0}^{N-1-i}2^{-r/2}\,2^{(i+r)/2}|\Delta f_{i+r}|
\]
and the triangle inequality in $\ell_2$ over $i$.

\begin{lemma}\label{lem:endpoint}
For $f_i\in Z_i$ we have
\begin{equation}\label{eq:endpoint}
 W(f_N)^2\lesssim \en(f_\bullet)+\sum_{i<N}2^i
                             \sigma_{k_{i+1}}(f_i)^2 .
\end{equation}
Given $f_N=z\in Z$, there exist $f_i\in Z_i$ with
$\#\supp f_i\le k_i$ for $i<N$ and $\en(f_\bullet)\lesssim W(z)^2$.
The same assertions hold for $V$ in place of each $Z_i$ and
$\rho$ in place of $W$.
\end{lemma}

\begin{proof}
For the first assertion use $\sigma_{k_0}(f_N)\le |f_N|$ and
\[
 \sigma_{k_{i+1}}(f_N)\le |f_N-f_i|+\sigma_{k_{i+1}}(f_i) .
\]
The block in $V_i$ of $f_N$ has norm at most $|f_N-f_i|$, since
this block vanishes in $f_i$. Summation and \eqref{eq:hardy} give
\eqref{eq:endpoint}.

For the converse retain the $k_i$ largest scalar coordinates of $z$
and delete those outside $Z_i$ to obtain $f_i$. Then
\[
 |z-f_i|^2\le \sigma_{k_i}(z)^2+\sum_{t=i}^{N-1}|u_t|^2 .
\]
The sum of these estimates with weights $2^i$ is at most $2W(z)^2$
since $\sum_{i=0}^t2^i\le 2^{t+1}$. Bounding $|\Delta f_i|$ by
$|z-f_i|+|z-f_{i+1}|$ proves the assertion. Taking the auxiliary
blocks equal to zero gives the statements for $V$.
\end{proof}

Define the function
\[
 G(x)^2=\rho(x)^2+2^N C_N[x]\qquad(x\in V).
\]
The following estimates are uniform in the number of steps. The
identity $S_NL_N=I$ is exact even though the approximation of
matrices in Lemma~\ref{lem:local} is only tested on sparse vectors.

\begin{proposition}\label{prop:main}
For the matrices \eqref{eq:back} and the maps of
Section~\ref{sec:lift} we have
\begin{equation}\label{eq:both}
 G(S_N z)\lesssim W(z),\qquad W(L_N x)\lesssim G(x).
\end{equation}
\end{proposition}

\begin{proof}
If $0\le B\le I/2$, then for any $a,e$,
\begin{align}
 B[a]&\le B[a-e]+\tfrac14|Ba|^2+4|e|^2,\label{eq:mix1}\\
 B[a-e]&\le B[a]+\tfrac14|Ba|^2+5|e|^2 .\label{eq:mix2}
\end{align}
Both follow by expanding and bounding the mixed term by
$2|Ba|\,|e|$. For a sequence $x_i\in V$ let
\[
 U=\sum_{i<N}2^i|C_i x_i|^2,\qquad T=2^N C_N[x_N].
\]
In each summation the shifted square terms satisfy
\begin{equation}\label{eq:shift}
 \sum_{i<N}2^{i+1}|C_{i+1}x_{i+1}|^2\le U+\tfrac12 T,
\end{equation}
because $C_N^2\le C_N/2$.

\smallskip
\noindent\emph{The estimate for $S_N$.}
Choose $z_i\in Z_i$ for $z_N=z$ as in Lemma~\ref{lem:endpoint}
and put $x_i=S_i z_i$. In particular $\en(z_\bullet)\lesssim W(z)^2$.
The block in $V_i$ of $z_i$ is zero. By \eqref{eq:S},
\begin{equation}\label{eq:forcing}
 x_{i+1}=(I-C_i)x_i+e_i,\qquad
 e_i=S_{i+1}\Delta z_i,\qquad |e_i|\le|\Delta z_i|.
\end{equation}
By \eqref{eq:sparse-images} there is $y_i$ with at most $k_{i+1}$
nonzero coordinates and $|x_i-y_i|\le\eps_i|z_i|$ for $i<N$.
One can take a coordinate truncation of $x_i$, so
$|y_i|\le |x_i|\le|z_i|$. Apply \eqref{eq:forward} to $y_i$ and
use
\[
 |B[x_i]-B[y_i]|\le\|B\|\,|x_i-y_i|(|x_i|+|y_i|)
\]
on each quadratic form. Their norms are uniformly bounded. Thus
\begin{equation}\label{eq:forward2}
 2C_{i+1}[x_{i+1}-e_i]+|C_i x_i|^2
 \le C_i[x_i]+c\eps_i |z_i|^2
\end{equation}
for an absolute $c$.

Use \eqref{eq:mix1} at $a=x_{i+1}$ with $B=C_{i+1}$ and
$e=e_i$ in \eqref{eq:forward2}. Multiply by $2^i$ and sum.
The terms $2^i C_i[x_i]$ telescope, and \eqref{eq:shift} gives
\[
 U+T\le C_0[x_0]+\tfrac14(U+\tfrac12 T)
       +8\sum_{i<N}2^i|e_i|^2+c\sum_{i<N}2^i\eps_i|z_i|^2.
\]
Since the left side after absorption is $\tfrac34 U+\tfrac78 T$,
\eqref{eq:hardy} and the summability of $2^i\eps_i$ give
$U+T\lesssim\en(z_\bullet)$. Since $\Delta x_i=-C_i x_i+e_i$,
we obtain $\en(x_\bullet)+T\lesssim\en(z_\bullet)$.
Finally, \eqref{eq:endpoint} on $V$ and \eqref{eq:sparse-images}
give
\[
 \rho(x_N)^2+T
 \lesssim \en(x_\bullet)+T+\sum_{i<N}2^i\eps_i^2 |z_i|^2
 \lesssim W(z)^2 .
\]

\smallskip
\noindent\emph{The estimate for $L_N$.}
This time choose $x_i\in V$ for $x_N=x$ as in
Lemma~\ref{lem:endpoint}, so that $\en(x_\bullet)\lesssim\rho(x)^2$.
For $i<N$, $x_i$ itself has at most $k_i$ nonzero coordinates.
We apply \eqref{eq:reverse} directly, then use \eqref{eq:mix2}
with $a=x_{i+1}$, $e=\Delta x_i$ and $B=C_{i+1}$. Summing with
weights $2^i$ as before gives
\[
 C_0[x_0]+U\le T+\tfrac14(U+\tfrac12 T)
      +10\sum_{i<N}2^i|\Delta x_i|^2
      +\sum_{i<N}2^i\eps_i |x_i|^2 .
\]
Consequently $U\lesssim T+\en(x_\bullet)$. Put $z_i=L_i x_i$.
By \eqref{eq:lift},
\[
 |\Delta z_i|\le |L_{i+1}\Delta x_i|+|(L_{i+1}-L_i)x_i|
 \le 12|\Delta x_i|+20|C_i x_i|.
\]
It follows that $\en(z_\bullet)\lesssim \en(x_\bullet)+T$.
Since $z_i\in Z_i$ and
$\sigma_{k_{i+1}}(z_i)\le\eps_i|x_i|$ for $i<N$, another
application of Lemma~\ref{lem:endpoint} gives
\[
 W(L_Nx)^2\lesssim \en(z_\bullet)+
            \sum_{i<N}2^i\eps_i^2|x_i|^2
 \lesssim \rho(x)^2+T .
\]
This proves the second estimate.
\end{proof}

\section{Complemented copies}\label{sec:limit}

We first factor the identity of a subspace of a finite coordinate
section. We keep track of the Euclidean norms separately.

\begin{proposition}\label{prop:finite}
For every subspace $E$ of the first $n$ coordinates of $X$ there
are operators $J_E:E\to X$ and $R_E:X\to E$ such that
\[
 R_E J_E=I_E,\qquad \|J_E\|,\|R_E\|\lesssim 1,\qquad
 |J_E y|\le12|y|,\quad |R_E x|\le |x|.
\]
The range of $J_E$ is supported on a finite set of coordinates.
\end{proposition}

\begin{proof}
Choose $N$ large enough for \eqref{eq:dim}, as is possible by
\eqref{eq:growth}. Let $P$ be Euclidean orthogonal projection in
$V=\F^n$ onto $E$, and take $C_N=(I-P)/2$. For $v\in V$ we have
$\rho(v)^2\le 2^N|v|^2$ since $n\le k_N$. Hence
\begin{equation}\label{eq:project}
 \|Pv\|_X\le\|v\|_X+\|(I-P)v\|_X
 \lesssim \rho(v)+2^{N/2}|(I-P)v|\lesssim G(v).
\end{equation}
On $E$ we have $G(y)=\rho(y)$. With $D$ from Lemma~\ref{lem:blocks},
put
\[
 J_E=DL_N|_E,\qquad R_E=P S_N D^* .
\]
Then $R_EJ_E=I_E$ by $D^*D=I_Z$ and $S_NL_N=I_V$.
Proposition~\ref{prop:main}, Lemma~\ref{lem:blocks} and
\eqref{eq:project} give
\[
 \|J_E y\|_X\lesssim W(L_N y)\lesssim G(y)\le\|y\|_X,\qquad
 \|R_E x\|_X\lesssim G(S_ND^*x)\lesssim W(D^*x)\lesssim\|x\|_X .
\]
The Euclidean estimates follow directly from the definitions.
\end{proof}

\begin{proof}[Proof of the Main Theorem]
Use the space of Section~\ref{sec:space} for the sequence fixed in
Section~\ref{sec:cuts}. Let $Y\ne\{0\}$ be a closed subspace of $X$,
choose $(y_j)_{j\ge1}$ dense in its unit sphere, and set
$Y_m=\operatorname{span}\{y_1,\ldots,y_m\}$. Write $P_n$ for
restriction to the first $n$ coordinates. For each $m$ choose $n_m$
so that $T_m=P_{n_m}|_{Y_m}$ satisfies
\[
 \|T_m y\|_X\ge\tfrac12\|y\|_X,\qquad
 |T_m y|\ge\tfrac12 |y|\qquad(y\in Y_m).
\]
Indeed the projections converge to the identity uniformly on
the respective unit spheres of this finite-dimensional space.
Apply Proposition~\ref{prop:finite} to $E_m=T_m Y_m$ and put
\[
 J_m=J_{E_m}T_m:Y_m\to X,\qquad
 R_m=T_m^{-1}R_{E_m}:X\to Y_m .
\]
Then $R_mJ_m=I_{Y_m}$. Both maps are uniformly bounded in both
the $X$ and the Euclidean norms.

\smallskip
\noindent\emph{A common rearrangement.}
We arrange that $J_m y_j$ converges strongly in $\ell_2$ along a
single subsequence for every fixed $j$. For this purpose put
\[
 g_m=\sum_{j=1}^m 2^{-j}\operatorname{abs}(J_m y_j),
\]
where $\operatorname{abs}$ denotes the coordinatewise modulus.
Each $g_m$ has finite support. By the triangle inequality and
symmetry, $\|g_m\|_X\le\sum_{j=1}^m2^{-j}\|J_m y_j\|_X\lesssim 1$.
Choose a permutation $\pi_m$ of the coordinates which makes $g_m$
nonincreasing. Replace $J_m$ by $\pi_m J_m$, $R_m$ by
$R_m\pi_m^{-1}$ and $g_m$ by $\pi_m g_m$. This preserves the identity
and all bounds. For $m\ge j$ we now have
\begin{equation}\label{eq:tight}
 |(I-P_{k_s})J_m y_j|
 \le 2^j |(I-P_{k_s})g_m|
 =2^j \sigma_{k_s}(g_m)\lesssim 2^{j-s/2}.
\end{equation}
This uniform tail bound and boundedness of each finite section give
relative compactness of $(J_m y_j)_{m\ge j}$ in $\ell_2$.

\smallskip
\noindent\emph{Taking the limit.}
By reflexivity and diagonal extraction we can assume that each
$J_m y_j$ converges weakly in $X$ and, by \eqref{eq:tight}, strongly
in $\ell_2$. The two limits agree since $X\subset\ell_2$ continuously.
By linearity the same holds for all $y\in\bigcup_m Y_m$,
where $J_m y$ is defined for all sufficiently large $m$.
Write $Jy$ for the limit. The uniform bounds pass to $J$ by weak
lower semicontinuity in $X$ and strong convergence in $\ell_2$.
Extend $J$ to $Y$ by density.

Since $X$ is separable and $Y$ is reflexive, a further subsequence
of the $R_m$ converges pointwise weakly on $X$ to a bounded
operator $R:X\to Y$. Indeed, take weak limits on a countable dense
set and use the uniform norm bound to extend the convergence to all
of $X$. Weak convergence in $Y$ implies weak convergence in $\ell_2$,
so the Euclidean bound also passes to $R$.

Finally fix $y\in\bigcup_mY_m$. For all sufficiently large $m$,
\[
 |R_m Jy-y|=|R_m(Jy-J_m y)|\le 2|Jy-J_m y|\longrightarrow 0 .
\]
Since $R_m Jy$ also converges weakly in $\ell_2$ to $RJy$, uniqueness
of the weak limit gives $RJy=y$. By continuity this identity
holds on $Y$. The zero subspace is immediate, and Lemma~\ref{lem:X}
gives the remaining assertions.
\end{proof}

\begin{corollary}
There is a constant $M$ such that each closed subspace $Y\subset X$
admits a sequence of finite-rank operators $A_n:Y\to Y$ with
$A_n y\to y$ for all $y\in Y$ and
\[
 \sup_{n\ge1}\ \sup_{|\theta_j|\le1}
 \left\|\sum_{j=1}^n\theta_j(A_j-A_{j-1})\right\|\le M,
 \qquad A_0=0 .
\]
Each difference has rank at most one, and for each $y\in Y$ the
series $\sum_{j\ge1}(A_j-A_{j-1})y$ converges unconditionally to $y$.
\end{corollary}

\begin{proof}
Take $A_n=RP_nJ$. The sum equals $R D_\theta J$, where
$D_\theta$ is the diagonal operator with entries
$\theta_1,\ldots,\theta_n,0,\ldots$. By $1$-unconditionality it is
a contraction. Thus $M=K^2$ works. Applying $R$ to the unconditional
coordinate expansion of $Jy$ gives the last assertion.
\end{proof}

\section*{Acknowledgment}
GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to
providing the prompts. The author contributed no original mathematical
work or text.

\end{document}